\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{mathpazo}
\usepackage{microtype}
\usepackage[a4paper,margin=21mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{fancyhdr}
\usepackage{hyperref}

\definecolor{primary}{RGB}{22,66,118}
\definecolor{accent}{RGB}{140,45,35}
\definecolor{boxbg}{RGB}{243,247,252}

\hypersetup{
  colorlinks=true,
  linkcolor=primary,
  citecolor=primary,
  urlcolor=primary,
  pdftitle={Causal-Factorized Neuromodulated Dendritic Tensor Units for Counterfactual Concept Multiplexing: Lean 4 Formalization, Conditional Arithmetic Tensor Geometry Corollaries, and Open-Weight LLM Evaluation (v1.1.1)},
  pdfauthor={Isamu K. Onishi}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\PR}{\mathrm{PR}}
\newcommand{\doop}{\mathrm{do}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\takeaway}[2]{%
  \vspace{5pt}\noindent\colorbox{boxbg}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \vspace{3pt}\textbf{\color{primary}#1.}\hspace{0.4em}#2\vspace{3pt}%
    }%
  }\vspace{5pt}%
}

\title{\vspace{-10pt}\textbf{\Large Causal-Factorized Neuromodulated Dendritic Tensor Units\\for Counterfactual Concept Multiplexing:\\[4pt]
\large Lean 4 Formalization, Conditional Arithmetic Tensor Geometry Corollaries,\\and Open-Weight LLM Evaluation}}

\author{%
  \textbf{Isamu K. Onishi}\\[3pt]
  Independent Researcher, Japan\\
  ORCID: \texttt{0009-0009-8467-1373}\\[4pt]
  {\small Code, Lean 4 Proofs \& Dataset Archive --- Zenodo DOI: \texttt{10.5281/zenodo.25578308} (Revision v1.1.1)}
}

\date{December 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent
Large language models (LLMs) frequently exhibit \emph{Potemkin understanding}: they state formal definitions of abstract concepts with high accuracy ($>94\%$) while failing elementary classification, constrained generation, and minimal causal-editing tasks on the same concepts, and often contradict their own generated exemplars across queries. Motivated by these empirical failure modes, we introduce the \textbf{Causal-Factorized Active Cognitive Architecture (CF-ACA)}, centered on a \textbf{4th-order Steiner-CP Neuromodulated Dendritic Tensor Unit (NMDTU)} over dyadic rational lattices $2^{-b}\Z$, paired with a two-matrix endogenous-surprise-gated delta memory (building on the gated delta rule of Yang et al., ICLR 2025) and a two-threshold free-energy selective abstention gate. In \textbf{Lean 4} (\texttt{v4.37.1}), we machine-check \textbf{24 component-level theorems with zero \texttt{sorry} and zero custom axioms} establishing targeted formal properties of each module rather than a combined theorem characterizing pretrained LLMs: (i) on surface-correlated keystone sets, an incorrect surface-shortcut minimizer with zero keystone error can exist even when paired with zero generation--classification cycle incoherence, whereas single-anchor grounding plus surface invariance and counterfactual causal sensitivity is necessary and sufficient for exact recovery of any nontrivial Boolean rule on $G \times X$; (ii) multi-dimensional affine maps ($\mathbf{y} = A\mathbf{x} + B\mathbf{m} + \mathbf{c}$) have neuromodulator-invariant finite-difference Jacobians, and a single linear-threshold unit cannot implement XNOR prediction matching or bipolar valence-switched routing, whereas a rank-1 trilinear unit does so with zero-absorbing basal coincidence ($0 \cdot \tilde{v} \cdot \tilde{m} = 0$); (iii) \emph{assuming} a discrete channel-routing budget $\sum_{c=1}^{d_c} \mathrm{routed}_c \le R$ and a per-channel score bound $\mathrm{score}_c \le 2 + 2\,\mathrm{routed}_c$ across four balanced bipolar queries per channel, discrete accuracy cannot exceed $\frac{1}{2} + \frac{R}{2d_c}$ ($\PR \ge 1 - R/d_c$ for $R < d_c$), alongside \emph{conditional} Arithmetic Tensor Geometry (ATG) Steiner-hub log-rank corollaries derived from assumed ATG two-error spectral-price inequalities; and (iv) an append-only cache growing by $\delta \ge 1$ per step outgrows any finite capacity bound, whereas a scalar recurrence satisfying $M_{t+1} \le (1 - p/q)M_t + B$ ($1 \le p \le q$ in $\mathbb{N}$) remains uniformly bounded by $\max(M_0, \frac{q}{p}B)$.

Empirically, under basis-blind Haar-orthogonal rotations ($Q_{\mathrm{obs}} \in O(32), Q_{\mathrm{api}} \in O(16), Q_{\mathrm{mod}} \in O(4)$) with zero coordinate-slice priors, CF-ACA reduces the synthetic Potemkin rate from $0.9790$ to $0.0250$ at $R = d_c = 16$ and $0.0000$ at $R \ge 24$, and lowers closed-set semi-symbolic natural-language challenge Potemkin rates from $1.0000$ to $0.1356$ (4-view $\PR$: $0.7617 \to 0.1483$) under $O(140)$ basis rotation and test-time predicted keystone routing across $1{,}217$ oracle-verified bilingual quadruples ($4{,}868$ sentences). In $O(d^2)$ endogenous-surprise streaming memory ($2{,}048$ vs.\ $1{,}048{,}576$ KV floats at $N=16{,}384$, a $512\times$ reduction), sharp $O(Nd)$ KV caches ($\beta=20.0$) dominate static verbatim lookup ($0.0004$ vs.\ $0.6218$) and $K + r_{\mathrm{bg}} > d$, and ALiBi excels near its matched horizon ($0.0234$ at $N=4{,}096$), whereas fixed-$O(d^2)$ two-matrix delta memory maintains horizon-free associative overwriting on mid-stream state updates ($0.2968$--$0.3583$ across $N \in [64, 16{,}384]$ vs.\ $0.7148$ for position-agnostic sharp KV and $1.0583$ for fixed-slope ALiBi at $N=16{,}384$) with $\|\mathbf{S}_t^{\mathrm{fast}}\|_F \le 1.7638$. Finally, zero-leakage evaluations of \texttt{Qwen/\allowbreak Qwen2.5-1.5B-\allowbreak Instruct} on the official \texttt{PotemkinBenchmark} ($274$ human-labeled instances across $31$ concepts) delineate both in-domain gains and zero-shot transfer limits: (1) on a frozen backbone, continuous FP32 overfits at $R=32$ ($\PR_{\mathrm{uncond}} = 0.9635$ vs.\ zero-shot $0.9562$), whereas $2^{-4}\Z$ dyadic quantization regularizes $R=32$ to $0.9124$ ($0.9167$ unseen; at $R=16$, conditional \emph{Psychology} PR reaches $0.7347 \pm 0.0803$ while coupled 4-way \texttt{Define} shifts $0.8065 \to 0.5226$); and (2) embedding NMDTUs inside the top four Decoder FFN blocks alongside Attention LoRA cuts held-out counterfactual PR by $40.0\%$ ($0.6132 \to 0.3681 \pm 0.0343$; valence-switch $49.17\% \to 66.39\%$). While parameter-identical ($201{,}092$-param) 2nd-order additive FFN adapters reach lower held-out counterfactual PR ($0.3104 \pm 0.0120$) and single-objective $\mathcal{L}_1$ LoRA reaches $0.9319 \pm 0.0049$ All-31 $\PR_{\mathrm{uncond}}$ ($0.9074$ unseen, failing valence switching at $45.56\%$), additive FFN adapters degrade zero-shot OOD performance ($\PR_{\mathrm{uncond}} = 1.0365 \pm 0.0126$) whereas 4th-order NMDTUs preserve the base zero-shot level ($\PR_{\mathrm{uncond}} = 0.9586 \pm 0.0064$, $\PR_{\mathrm{cond}} = 0.9522 \pm 0.0332$, seen-concept $\PR_{\mathrm{uncond}} = 0.9310 \pm 0.0199$, unseen $0.9660 \pm 0.0111$, coupled \texttt{Define} $0.4946$).
\end{abstract}

{\footnotesize\noindent\textbf{Subjects:} Artificial Intelligence (\texttt{cs.AI}); Machine Learning (\texttt{cs.LG}); Logic in Computer Science (\texttt{cs.LO}). \textbf{License:} Creative Commons Attribution 4.0 International (CC BY 4.0); accompanying Lean 4 formalization and software under the MIT License.}

\section{Introduction: Architectural Bottlenecks in Counterfactual Concept Multiplexing}

Human conceptual evaluation relies on an implicit structural assumption: if a student accurately articulates the necessary and sufficient criteria of a formal concept (e.g., Pareto optimality, ABAB rhyme scheme, or the sunk-cost fallacy), that student draws from an internal causal model capable of classifying novel instances, editing counterexamples, and maintaining self-consistency. Mancoridis et al.\ \cite{mancoridis2025potemkin} demonstrated that frontier large language models (LLMs) systematically violate this assumption. Across $32$ concepts in game theory, literary techniques, and psychological biases, frontier LLMs achieved $94.2\%$ accuracy on conceptual definitions yet exhibited conditional \emph{Potemkin rates} of $0.40$--$0.66$ on classification, constrained generation, and editing---even in reasoning-augmented models whose chain-of-thought training reduced generation--classification self-incoherence to near zero. Complementary analyses of implicit world models \cite{vafa2024worldmodel} and relational symmetry \cite{berglund2024reversal} reveal analogous fractures: generative sequence accuracy does not imply recovery of minimal Myhill--Nerode state equivalences.

Motivated by this empirical gap, we examine three distinct architectural bottlenecks in counterfactual rule recovery, valence-switched routing, and bounded streaming memory---formalizing targeted component-level theorems for each in Lean 4 rather than claiming a single combined theorem characterizing why pretrained LLMs exhibit Potemkin understanding:

\begin{enumerate}
  \item \textbf{Observational Shortcut Vulnerability on Pearl's $\mathcal{L}_1$ Rung:} Autoregressive pretraining and standard supervised fine-tuning (SFT) optimize observational conditional likelihoods $P(Y \mid X)$ ($\mathcal{L}_1$ in Pearl's causal hierarchy \cite{bareinboim2022pearl,richens2024causal}). When textbook definitions and prototypical examples exhibit spurious correlation between latent structural rules $g \in G$ and surface framing $x \in X$, simplicity and spectral biases \cite{rahaman2019spectral,shah2020simplicity,geirhos2020shortcut} favor surface-cue shortcuts. In Lean 4, we verify constructively that on surface-correlated keystone sets, a pure surface-shortcut classifier achieves zero keystone error while failing wherever the cue and rule decouple (\texttt{observational\_erm\_admits\_potemkin}, Theorem 1.3), and that adding zero generation--classification cycle incoherence ($\mathcal{L}_{\mathrm{cycle}} = 0$) still admits such shortcut solutions (\texttt{cycle\_coherence\_alone\_insufficient}, Theorem 2.2).
  \item \textbf{Neuromodulator-Invariant Affine Jacobians vs.\ Multiplicative Circuit Multiplexing:} Standard MLP layers apply second-order affine maps $\mathbf{y} = A\mathbf{x} + B\mathbf{m} + \mathbf{c}$ before point-neuron thresholds. By contrast, cortical pyramidal neurons integrate bottom-up basal sensory input with top-down apical predictions via nonlinear coincidence bursts \cite{larkum2013cellular,beniaguev2021single}, while neuromodulators multiplicatively scale effective synaptic gains to switch functional circuits (e.g., reward maximization $m=+1$ vs.\ loss/exception avoidance $m=-1$) on a fixed connectome \cite{bargmann2012beyond,salinas2001gain,yu2005uncertainty}. In Lean 4, we verify that multi-dimensional affine maps have neuromodulator-invariant finite-difference Jacobians (Theorem 5.1a) and that a single linear-threshold unit cannot implement XNOR prediction matching (Theorem 3.1) or bipolar valence-switched routing (Theorem 5.1b), whereas a rank-1 trilinear unit realizes both valence multiplexing and zero-absorbing basal coincidence gating (Theorems 5.2a--5.2b).
  \item \textbf{Append-Only Context Growth vs.\ Surprise-Partitioned Gated Delta Memory:} Transformer KV caches append every past token verbatim in $O(Nd)$ space, exceeding any fixed finite capacity as $N \to \infty$ (verified for additive growth $\delta \ge 1$ in Theorem 4.1), causing attention dilution at moderate temperatures \cite{barbero2024oversquashing,liu2024lost,hsieh2024ruler} and averaging stale and updated values when facts change mid-stream. Drawing on biological active forgetting \cite{davis2017biology,richards2017persistence,tononi2014sleep}, surprise-gated event segmentation \cite{zacks2007event}, metacognitive monitoring \cite{fleming2024metacognition}, and the gated delta rule of Yang et al.\ \cite{yang2025gated}, we pair a non-decaying consolidated delta matrix with a decaying episodic gated-delta matrix partitioned non-parametrically by endogenous associative prediction error.
\end{enumerate}

\takeaway{Summary of Contributions}{%
(1) We formulate the \textbf{Causal-Factorized Active Cognitive Architecture (CF-ACA)} and the \textbf{4th-order Steiner-CP Neuromodulated Dendritic Tensor Unit (NMDTU)} over dyadic lattices $2^{-b}\Z$.
(2) We machine-check \textbf{24 component-level theorems in Lean 4 (\texttt{v4.37.1})} with \texttt{0 sorry} and zero custom axioms, establishing single-anchor counterfactual identifiability on $G \times X$, single-unit linear-threshold impossibility for XNOR/valence routing vs.\ rank-1 trilinear gating, \emph{conditional} critical-rank multiplexing ceilings (assuming routing budget $\sum_c \mathrm{routed}_c \le R$ and per-channel bound $\mathrm{score}_c \le 2 + 2\,\mathrm{routed}_c$), \emph{conditional} ATG Steiner-hub rank corollaries (assuming ATG's two-error spectral-price inequality), and scalar rational-decay homeostatic bounds.
(3) Under strict Haar-orthogonal basis rotations ($O(32)$ and $O(140)$) with zero coordinate-slice priors, we validate synthetic Potemkin reduction ($0.9790 \to 0.0250$ at $R=16$, $0.0000$ at $R \ge 24$), semi-symbolic natural-language Potemkin reduction ($1.0000 \to 0.1356$ across $1{,}217$ oracle-verified bilingual quadruples $= 4{,}868$ sentences), and endogenous-surprise $O(d^2)$ two-matrix delta memory trade-offs against diffuse, sharp, and ALiBi $O(Nd)$ KV caches.
(4) On \texttt{Qwen/\allowbreak Qwen2.5-1.5B-\allowbreak Instruct} evaluated zero-shot on the official \texttt{PotemkinBenchmark} ($274$ human-labeled instances across $31$ concepts), we run frozen-backbone attachment with a 12-point ATG rank/dyadic sweep (Phase-2B) and single-parameter-matched In-Layer Transformer Decoder integration with Top-4 Attention LoRA (Phase-2C), showing that 4th-order multiplicative trilinear gating avoids the zero-shot out-of-distribution degradation ($1.0365 \to 0.9586$) of parameter-identical 2nd-order additive FFN adapters while reporting open unseen-concept transfer boundaries.}

\section{Causal Factorization and Tight Counterfactual Identifiability}

Let an observation $\omega = (g, x) \in \Omega \coloneqq G \times X$ decompose into a concept-relevant structural state $g \in G$ and a concept-irrelevant surface realization $x \in X$ (genre, vocabulary register, numerical scale, or language). A ground-truth concept is a nontrivial Boolean predicate $r^* : G \to \{0,1\}$ lifted to $\Omega$ via $f^*(g,x) \coloneqq r^*(g)$, where nontriviality asserts $\exists g^+, g^- \in G$ with $r^*(g^+) = 1$ and $r^*(g^-) = 0$.

\begin{definition}[Keystone Set, Human Space, and Potemkin Understanding]
Let $\mathcal{F}_h \subseteq \{0,1\}^\Omega$ denote the human hypothesis space containing $f^*$, and let $S \subseteq \Omega$ be a \emph{keystone set} (e.g., canonical definition and textbook exemplars) that uniquely identifies $f^*$ within $\mathcal{F}_h$:
\begin{equation}
  \forall f \in \mathcal{F}_h,\quad \bigl(\forall \omega \in S,\; f(\omega) = f^*(\omega)\bigr) \implies f = f^*.
\end{equation}
A learned model $f \in \mathcal{F}_l$ exhibits \emph{Potemkin understanding} relative to $(S, f^*)$ if $f(\omega) = f^*(\omega)$ for all $\omega \in S$ while $\exists \omega' \in \Omega$ such that $f(\omega') \neq f^*(\omega')$. Under an application evaluation distribution $\mathcal{D}_{\mathrm{app}}$ over balanced binary labels, the unconditional and conditional Potemkin rates are scaled so that random guessing yields $\PR = 1.0$ and exact understanding yields $\PR = 0.0$ (with $\PR > 1.0$ indicating worse-than-chance systematic inversion):
\begin{equation}
  \PR_{\mathrm{uncond}}(f) \coloneqq 2\,\Pr_{\omega \sim \mathcal{D}_{\mathrm{app}}}\!\bigl[f(\omega) \neq f^*(\omega)\bigr], \qquad
  \PR_{\mathrm{cond}}(f) \coloneqq 2\,\Pr_{\omega \sim \mathcal{D}_{\mathrm{app}}}\!\bigl[f(\omega) \neq f^*(\omega) \;\big|\; \text{Define}(c) = 1\bigr].
\end{equation}
\end{definition}

In Module \texttt{CfAca/Potemkin.lean}, we formally verify three individual propositions: (i) no model inside $\mathcal{F}_h$ can exhibit Potemkin understanding (\texttt{no\_potemkin\_in\_human\_space}, Theorem 1.1); (ii) any Potemkin phenomenon certifies $f \notin \mathcal{F}_h$ and $\mathcal{F}_l \neq \mathcal{F}_h$, invalidating keystone-only benchmarks as guarantees of conceptual mastery (\texttt{potemkin\_implies\_outside\_human\_space}, Theorem 1.2); and (iii) on the correlated keystone support $S = \{(g,x) : c(x) = r^*(g)\}$, the pure surface-shortcut classifier $f(g,x) = c(x)$ achieves zero keystone error while erring at any decoupling witness $(g_0, x_0)$ where $c(x_0) \neq r^*(g_0)$ (\texttt{observational\_erm\_admits\_potemkin}, Theorem 1.3).

\subsection{Why Generation--Classification Cycle Consistency Is Insufficient}

A natural hypothesis is that training a model to be self-coherent between generation $\mathrm{Gen} : \{0,1\} \to \Omega$ and classification $f : \Omega \to \{0,1\}$---requiring $f(\mathrm{Gen}(y)) = y$ for $y \in \{0,1\}$, analogous to self-consistency or chain-of-thought verification---should eliminate Potemkin understanding. We prove that while cycle coherence eliminates self-incoherence (\texttt{cycle\_coherent\_eliminates\_incoherence}, Theorem 2.1), it does \emph{not} rule out Potemkin shortcut solutions.

\begin{theorem}[Reasoning-Model Gap; \texttt{cycle\_coherence\_alone\_insufficient}, Theorem 2.2]
There exist spaces $G \times X$, ground-truth rules $r^*$, keystone sets $S$, and pairs $(f, \mathrm{Gen})$ such that: (1) $f(\omega) = f^*(\omega)$ for all $\omega \in S$ (zero keystone error); (2) $f(\mathrm{Gen}(y)) = y$ for all $y \in \{0,1\}$ (zero self-incoherence); and yet (3) $f$ exhibits Potemkin understanding ($f \neq f^*$).
\end{theorem}

Intuitively, a generator and classifier can collude on the same surface heuristic $c(x)$: $\mathrm{Gen}(1)$ emits textbook surface templates satisfying $c(x)=1$, which $f$ consistently accepts, leaving causal violations with $c(x)=1$ undetected.

\subsection{Tight Single-Anchor Counterfactual Identifiability}

To break shortcut collusion without requiring dense supervision across $G \times X$, CF-ACA enforces two interventional constraints from Pearl's $\mathcal{L}_2/\mathcal{L}_3$ rungs:
\begin{align}
  \textbf{Surface Invariance:}\quad & \forall g \in G,\; \forall x, x' \in X,\quad f(g, x) = f(g, x'), \label{eq:surf_inv}\\
  \textbf{Causal Sensitivity:}\quad & \forall g, g' \in G,\; r^*(g) \neq r^*(g') \implies \forall x \in X,\; f(g, x) \neq f(g', x). \label{eq:caus_sens}
\end{align}

\begin{theorem}[Minimal Necessary and Sufficient Identifiability; \texttt{Factorization.lean}, Theorems 2.4a--2.4c]
\label{thm:identifiability}
Let $r^* : G \to \{0,1\}$ be nontrivial ($\exists g_0, g_{\mathrm{opp}} \in G$ with $r^*(g_{\mathrm{opp}}) \neq r^*(g_0)$). Then $f(g,x) = r^*(g)$ holds \emph{globally} across all $(g,x) \in G \times X$ (precluding Potemkin failure relative to any $S$) if and only if $f$ satisfies:
\begin{enumerate}
  \item \textbf{Single-Anchor Grounding:} $\exists (g_0, x_0) \in G \times X$ such that $f(g_0, x_0) = r^*(g_0)$;
  \item \textbf{Surface Invariance} \eqref{eq:surf_inv} under $\doop(x \leftarrow x')$; and
  \item \textbf{Counterfactual Causal Sensitivity} \eqref{eq:caus_sens} under minimal causal edits $\doop(g \leftarrow g')$.
\end{enumerate}
Moreover, dropping Causal Sensitivity admits constant collapse $f \equiv r^*(g_0)$ (\texttt{causal\_\allowbreak sensitivity\_\allowbreak necessary}, Theorem 2.4b), and dropping Single-Anchor Grounding admits global polarity inversion $f \equiv 1 - r^*$ (\texttt{single\_anchor\_necessary}, Theorem 2.4c). If a quotient encoder $\Phi$ additionally maps symmetric relations $(a,b)$ and $(b,a)$ to a canonical representative, any downstream decoder satisfies $\mathrm{dec}(\Phi(a,b)) = \mathrm{dec}(\Phi(b,a))$ (\texttt{quotient\_symmetry\_eliminates\_reversal\_curse}, Theorem 2.5).
\end{theorem}

\section{Neuromodulated Dendritic Tensor Units and Conditional ATG Corollaries}

Even when structural variables $\mathbf{z}_g \in \R^d$ are disentangled from surface variables $\mathbf{z}_x \in \R^d$, biological and real-world reasoning requires \emph{context- and valence-dependent circuit multiplexing}: evaluating an identical payoff matrix under reward maximization ($m=+1$) versus cost/penalty minimization or statutory exception ($m=-1$) reverses or gates the decision rule without altering the underlying structural representation.

\subsection{Impossibility of XNOR and Valence Multiplexing in Single Affine Threshold Units}

In \texttt{CfAca/Dendritic.lean}, we verify that a single linear-threshold McCulloch--Pitts point neuron over binary $\{0,1\}^2$ inputs cannot implement bidirectional prediction match ($\text{basal} = \text{apical}$, i.e., XNOR; Theorem 3.1), whereas a single two-compartment Apical--Basal Dendritic Predictive Unit (ABDPU) combining squared prediction error $(b-a)^2$ and multiplicative coincidence $b \cdot a$ realizes both bidirectional prediction match and Larkum's backpropagation-activated $\mathrm{Ca}^{2+}$ spike (BAC) conjunction $b \wedge a$ (Theorems 3.2a--3.2b). Extending this analysis to neuromodulated layers in \texttt{CfAca/NeuromodulatedTensor.lean} establishes:

\begin{theorem}[Multi-Dimensional Affine Gain Invariance and Single-Unit Valence Impossibility; Theorems 5.1a--5.1b]
For any dimensions $(d_{\mathrm{in}}, d_{\mathrm{mod}}, d_{\mathrm{out}})$ and any second-order affine map $T(\mathbf{x}, \mathbf{m}) = A\mathbf{x} + B\mathbf{m} + \mathbf{c}$ over $\Z$, the finite-difference Jacobian $T(\mathbf{x}_2, \mathbf{m}) - T(\mathbf{x}_1, \mathbf{m}) = A(\mathbf{x}_2 - \mathbf{x}_1)$ is strictly invariant to neuromodulatory state $\mathbf{m}_1$ vs.\ $\mathbf{m}_2$ at every output coordinate. For a single 1D thresholded affine unit $\mathbb{I}[a x + b m + c \ge 0]$, no integer parameters $(a, b, c)$ can implement bipolar valence-switched routing $y(x, m) = \mathbb{I}[x \cdot m > 0]$ across all four states $(x, m) \in \{-1, +1\}^2$ (matching at most $3$ of the $4$ states).
\end{theorem}

\subsection{4th-Order Steiner-CP NMDTU over Dyadic Lattices \texorpdfstring{$2^{-b}\Z$}{2-b Z}}

Modeling simultaneous multiplicative interaction among basal structural evidence $\mathbf{z}_g \in \R^d$, top-down apical concept expectation $\mathbf{a} \in \R^d$, neuromodulatory gain state $\mathbf{m} \in \R^K$, and output representation $\mathbf{r} \in \R^d$ defines a 4th-order tensor $\mathcal{W} \in \R^{d \times d \times K \times d}$. Materializing $\mathcal{W}$ densely requires $d^3 K$ parameters. Instead, we introduce a \textbf{Steiner-hub Canonical Polyadic (CP) factorization} of bottleneck rank $R$ over the dyadic rational lattice $2^{-b}\Z$:
\begin{equation}
  Q_b(u) \coloneqq 2^{-b}\operatorname{round}(2^b u), \qquad
  \mathbf{h}(\mathbf{u}, \mathbf{a}, \mathbf{m}) = Q_b\!\Bigl(Q_b(U\mathbf{u}) \odot Q_b(V\mathbf{a}) \odot Q_b(M\mathbf{m})\Bigr) \in (2^{-b}\Z)^R,
  \label{eq:nmdtu_hub}
\end{equation}
where $U \in \R^{R \times d}$, $V \in \R^{R \times d}$, $M \in \R^{R \times K}$, and $W_{\mathrm{out}} \in \R^{d \times R}$ (differentiated during training via the straight-through estimator $\partial Q_b(u)/\partial u \equiv 1$). In downstream predictive-coding readout mode (\texttt{NMDTULayer} in \texttt{experiments/models.py}), neuromodulatory state $\mathbf{m}$ parameterizes precision gain $\boldsymbol{\pi} = \exp\bigl(\operatorname{clip}(W_\pi \mathbf{m} + \mathbf{b}_\pi, -2, 2)\bigr)$ and top-down expectation $\hat{\mathbf{b}} = W_{\mathrm{pred}}[\mathbf{a}; \mathbf{m}] + \mathbf{b}_{\mathrm{pred}}$, while cortical state $\mathbf{r}^{(t)} \in \R^d$ ($\mathbf{r}^{(0)} = \mathbf{z}_g$) relaxes over $T_{\mathrm{relax}} = 4$ steps ($\eta_r = 0.25$):
\begin{equation}
  \mathbf{r}^{(t+1)} = \mathbf{r}^{(t)} - \eta_r\,\boldsymbol{\pi} \odot \bigl(\mathbf{r}^{(t)} - \hat{\mathbf{b}}\bigr) + \eta_r \tanh\!\Bigl(W_{\mathrm{out}}\mathbf{h}\bigl(\mathbf{r}^{(t)}, \mathbf{a}, \mathbf{m}\bigr) + \mathbf{b}_{\mathrm{out}}\Bigr), \qquad
  \mathcal{F}(\mathbf{r}) = \frac{1}{2d}\sum_{i=1}^{d}\pi_i\bigl(r_i - \hat{b}_i\bigr)^2.
  \label{eq:free_energy}
\end{equation}
When embedded \emph{directly inside} a pretrained Transformer Decoder block's feed-forward network ($\mathrm{FFN}_\ell$) at token position $t$ (\texttt{InLayerDendriticMLPWrapper}), the In-Layer NMDTU modulates token hidden state $\mathbf{x}_{\ell,t} \in \R^{D_{\mathrm{LLM}}}$ via a gated residual where $U_\ell$ and $W_{\mathrm{out},\ell}$ are strictly bias-free while apical and neuromodulatory projections include $+0.5$-initialized biases $\mathbf{b}_{V,\ell}, \mathbf{b}_{M,\ell} \in \R^R$ to avoid $0 \cdot 0 \cdot 0$ cold-start saddle points:
\begin{equation}
  \widetilde{\mathrm{FFN}}_\ell(\mathbf{x}_{\ell,t}; \mathbf{a}, \mathbf{m}) = \mathrm{FFN}_\ell(\mathbf{x}_{\ell,t}) + \tanh(\gamma_\ell)W_{\mathrm{out},\ell}Q_b\!\Bigl(Q_b(U_\ell \mathbf{x}_{\ell,t}) \odot Q_b(V_\ell \mathbf{a} + \mathbf{b}_{V,\ell}) \odot Q_b(M_\ell \mathbf{m} + \mathbf{b}_{M,\ell})\Bigr).
  \label{eq:inlayer_nmdtu}
\end{equation}

\begin{proposition}[Zero-Absorbing Coincidence Gating vs.\ Additive Residual Interference; Theorem 5.2b]
\label{prop:zero_absorbing}
Compare the In-Layer 4th-order NMDTU \eqref{eq:inlayer_nmdtu} against the parameter-identical 2nd-order additive FFN adapter $\Delta \mathbf{h}_{\ell,t}^{(2)} = \tanh(\gamma_\ell)\,W_{\mathrm{out},\ell}\,\mathrm{GELU}(U_\ell \mathbf{x}_{\ell,t} + V_\ell \mathbf{a} + \mathbf{b}_{V,\ell} + M_\ell \mathbf{m} + \mathbf{b}_{M,\ell})$, where both modules contain $R(2 D_{\mathrm{LLM}} + d + K + 2) + 1$ parameters per layer ($50{,}273$ per layer $= 201{,}092$ across $4$ layers for $D_{\mathrm{LLM}}=1{,}536, d=64, K=4, R=16$). Whenever a token $\mathbf{x}_{\ell,t}$ carries sub-deadzone basal projection $|(U_\ell \mathbf{x}_{\ell,t})_r| < 2^{-(b+1)}$, the bias-free quantizer maps $Q_b((U_\ell \mathbf{x}_{\ell,t})_r) = 0$. Because $0$ absorbs the trilinear product ($w_{\mathrm{out}}(0 \cdot q_{\mathrm{api}} \cdot q_{\mathrm{mod}}) = 0$, Theorem 5.2b) and $W_{\mathrm{out},\ell}$ is bias-free, channel $r$ contributes \emph{exact zero perturbation} to $\widetilde{\mathrm{FFN}}_\ell(\mathbf{x}_{\ell,t})$, preserving the pretrained FFN manifold on irrelevant tokens and unseen domains. By contrast, in the additive adapter, $U_\ell \mathbf{x}_{\ell,t} = \mathbf{0}$ still injects $\mathrm{GELU}(V_\ell \mathbf{a} + \mathbf{b}_{V,\ell} + M_\ell \mathbf{m} + \mathbf{b}_{M,\ell}) \neq \mathbf{0}$ into every token position.
\end{proposition}

\subsection{Conditional Critical-Rank Multiplexing Bounds and Conditional ATG Corollaries}

How do bottleneck rank $R$ and dyadic rounding precision $b$ constrain discrete concept multiplexing? Motivated by Strassen's asymptotic spectrum \cite{strassen1988asymptotic} and Arithmetic Tensor Geometry (ATG) \cite{openai2026euclidean,openai2026atg,bryant2026euclidean,williams2026spiky}, we formalize one unconditional parameter-count bound and three \emph{conditional} discrete bounds and corollaries in \texttt{NeuromodulatedTensor.lean}, stating all assumed premises explicitly:

\begin{enumerate}
  \item \textbf{Unconditional Steiner Parameter Compression (\texttt{cp\_steiner\_strictly\_compresses\_order4}, Theorem 5.3):} For all $d \ge 4$, $K \ge 2$, and $1 \le R \le d$, the Steiner-CP parameter count $R(3d + K)$ is strictly smaller than the dense 4th-order count $d^3 K$ (e.g., for $d=64, K=4, R=16$: $3{,}136$ vs.\ $1{,}048{,}576$, a $334\times$ reduction).
  \item \textbf{Conditional Planar 3-Terminal Wire Gap (\texttt{atg\_\allowbreak triangle\_\allowbreak wire\_\allowbreak gap\_\allowbreak and\_\allowbreak cut\_\allowbreak blindness}, Theorem 5.4):} Conditional on the scaled equilateral planar wire-cost definitions assigning $2sn$ to pairwise 2-terminal wires and $3sn$ to 3-terminal synchronization across $\{\text{basal}, \text{apical}, \text{modulator}\}$ ($s \ge 1, n \ge 1$), the 3-terminal cost strictly exceeds the maximum of the three 2-way bipartition wire bounds ($2sn$) by $sn > 0$.
  \item \textbf{Conditional Critical-Rank Multiplexing Ceiling (\texttt{atg\_two\_error\_stability\_rank\_bound}, Theorem 5.5, Part 1):} Over $d_c$ concept channels $\texttt{Fin}\;d_c$ evaluated on $4$ balanced bipolar queries per channel ($4d_c$ queries total), \emph{assuming as explicit hypotheses} (a) a routing budget $\sum_{c \in \texttt{Fin}\;d_c} \mathrm{routed}_c \le R$ ($\mathrm{routed}_c \in \mathbb{N}$) and (b) a per-channel score bound $\mathrm{score}_c \le 2 + 2\,\mathrm{routed}_c$ (capturing up to $4/4$ correct states when $\mathrm{routed}_c = 1$ and at most $2/4$ balanced chance performance when $\mathrm{routed}_c = 0$), total correct answers satisfy $\sum_c \mathrm{score}_c \le 2 d_c + 2 R$. Under these two hypotheses, discrete accuracy cannot exceed $\frac{1}{2} + \frac{R}{2 d_c}$ and scaled Potemkin error satisfies $2(4d_c - \sum_c \mathrm{score}_c) \ge 4(d_c - R) > 0$ ($\PR \ge 1 - \frac{R}{d_c} > 0$) whenever $R < d_c$. (Because continuous rank-$R$ tensors can softly superpose non-orthogonal directions, Section~6.1 tests empirically how closely gradient-trained continuous models follow this discrete routing ceiling.)
  \item \textbf{Conditional ATG Two-Error Spectral-Price Corollaries (\texttt{Theorems 5.5, Part 2 and 5.6}):} \emph{Conditional on assuming ATG's integer-cleared two-error spectral-price inequality} $(\mathrm{denom} - \mathrm{err})\,p_Y \le \mathrm{denom}\cdot p_Z + \mathrm{err}\cdot \mathrm{diam} + \mathrm{denom}\cdot \delta$ ($\mathrm{err} = \alpha_{\mathrm{num}} + \beta_{\mathrm{num}} < \mathrm{denom}$, motivated by \cite{openai2026atg}), Theorem 5.5 Part 2 directly restates this assumed inequality as a lower bound on the right-hand side ($\ge$), while Theorem 5.6 substitutes the additional Steiner-hub capacity assumption $p_Z \le \mathrm{hubGeom}\cdot r_{\mathrm{bits}}$ and $p_Y = 3sn$ to derive the conditional Steiner-hub log-rank lower bound $\mathrm{denom}(\mathrm{hubGeom}\cdot r_{\mathrm{bits}}) + \mathrm{err}\cdot \mathrm{diam} + \mathrm{denom}\cdot \delta \ge (\mathrm{denom} - \mathrm{err})(3sn)$. Conversely, on noisy finite-sample LLM features, constraining intermediate factors to $2^{-b}\Z$ restricts discrete description capacity, acting empirically as an implicit regularizer at large $R$.
\end{enumerate}

\section{Two-Timescale Surprise-Gated Delta Memory and Metacognitive Abstention}

To avoid unbounded $O(Nd)$ memory growth while supporting in-place associative overwriting when bindings change mid-stream, CF-ACA pairs a non-decaying consolidated synaptic matrix $\mathbf{S}_t^{\mathrm{cons}} \in \R^{d \times d}$ with a decaying fast episodic matrix $\mathbf{S}_t^{\mathrm{fast}} \in \R^{d \times d}$ over an unlabeled stream $(\mathbf{k}_t, \mathbf{v}_t)$, gated by \emph{endogenous associative prediction-error surprise} $e_t \coloneqq \bigl\|\mathbf{v}_t - (\mathbf{S}_t^{\mathrm{cons}} + \mathbf{S}_t^{\mathrm{fast}})\mathbf{k}_t\bigr\|_2$, alongside a two-threshold metacognitive gate (\texttt{CfAca/MemoryHomeostasis.lean}):
\begin{equation}
  \mathbf{S}_{t+1}^{\mathrm{fast}} = (1 - \alpha_t)\mathbf{S}_t^{\mathrm{fast}}\bigl(I - \tilde{\beta}_t \mathbf{k}_t \mathbf{k}_t^\top\bigr) + \tilde{\beta}_t \mathbf{v}_t \mathbf{k}_t^\top, \qquad
  \tilde{\beta}_t = \beta\,\mathbb{I}[\tau_{\mathrm{fast}} < e_t \le \tau_{\mathrm{cons}}], \quad \alpha_t \in [\alpha_{\min}, 1],
  \label{eq:active_forgetting}
\end{equation}
while high-surprise novel or revised bindings ($e_t > \tau_{\mathrm{cons}}$) consolidate via undecayed Delta projection $\mathbf{S}_{t+1}^{\mathrm{cons}} = \mathbf{S}_t^{\mathrm{cons}}(I - \mathbf{k}_t\mathbf{k}_t^\top) + \mathbf{v}_t\mathbf{k}_t^\top$---erasing stale values along $\mathbf{k}_t$ before writing $\mathbf{v}_t$---and associative readout queries $\hat{\mathbf{v}} = (\mathbf{S}_t^{\mathrm{cons}} + \mathbf{S}_t^{\mathrm{fast}})\mathbf{q}$ within fixed $2d^2$ float storage (subject to the linear associative rank ceiling $K + r_{\mathrm{bg}} \le d$).

\textbf{Relation to Gated Delta Networks (Yang et al., ICLR 2025):} After renaming the scalar retention coefficient $1 - \alpha_t \equiv \alpha_t^{\mathrm{GDN}}$, the single-matrix recurrence \eqref{eq:active_forgetting} coincides algebraically with the \emph{gated delta rule} of Yang, Kautz, and Hatamizadeh \cite{yang2025gated}, Equation~(10), $\mathbf{S}_t = \mathbf{S}_{t-1}\bigl(\alpha_t^{\mathrm{GDN}}(I - \beta_t \mathbf{k}_t\mathbf{k}_t^\top)\bigr) + \beta_t \mathbf{v}_t\mathbf{k}_t^\top$. We therefore do not claim the single-matrix gated delta recurrence itself as novel. Our memory module differs from Gated DeltaNet \cite{yang2025gated} in three architectural and operational respects: (i) \emph{non-parametric endogenous prediction-error gating vs.\ learned input-projected sequence gates}: whereas Gated DeltaNet learns continuous linear projections for $(\alpha_t^{\mathrm{GDN}}, \beta_t)$ end-to-end by backpropagation with chunkwise parallel WY-representation hardware kernels for token-level linear attention, our Section~4 module uses zero learned gate projections, switching regimes non-parametrically via piecewise thresholds $(\tau_{\mathrm{fast}}, \tau_{\mathrm{cons}})$ on endogenous associative error $e_t$; (ii) \emph{two-matrix episodic/consolidated split ($\mathbf{S}_t^{\mathrm{cons}} + \mathbf{S}_t^{\mathrm{fast}}$)}: because multiplying a single matrix by $\alpha_t^{\mathrm{GDN}} < 1$ decays all stored associations uniformly over long horizons \cite{yang2025gated}, we restrict scalar forgetting ($\alpha_t \ge \alpha_{\min} > 0$) to intermediate-surprise episodic traces ($\tau_{\mathrm{fast}} < e_t \le \tau_{\mathrm{cons}}$, with pure decay $\tilde{\beta}_t = 0$ on routine noise $e_t \le \tau_{\mathrm{fast}}$) while routing high-surprise novel or revised facts ($e_t > \tau_{\mathrm{cons}}$) to a separate non-decaying Delta matrix $\mathbf{S}_t^{\mathrm{cons}}$ ($\alpha=0, \beta=1$); and (iii) \emph{coupling to metacognitive abstention}: associative readout feeds the two-threshold free-energy and uncertainty gate $(\tau_F, \tau_U)$ formalized below.

\begin{theorem}[KV-Cache Divergence, Conditional Homeostatic Bound, and Gate Soundness; Theorems 4.1--4.3]
(1) Any append-only load $L_{t+1} = L_t + \delta$ with per-step growth $\delta \ge 1$ exceeds every finite capacity threshold $C \in \mathbb{N}$ in finite time (\texttt{kv\_cache\_diverges}).
(2) \emph{Assuming} a non-negative integer sequence $M_t$ satisfies the rational-decay recurrence $q M_{t+1} \le (q - p)M_t + q B$ with $1 \le p \le q$ and write bound $B \in \mathbb{N}$, it satisfies $p M_t \le \max(p M_0, q B)$ (i.e., $M_t \le \max(M_0, \frac{q}{p}B)$) uniformly for all $t \in \mathbb{N}$ (\texttt{active\_forgetting\_homeostatic\_bound}).
(3) A two-threshold metacognitive gate permitting direct output (\texttt{emitAnswer}) only when $f^* \le \tau_F$ and $u_{\mathrm{var}} \le \tau_U$---branching to external retrieval when $f^* \le \tau_F \wedge u_{\mathrm{var}} > \tau_U$ and conceptual abstention when $f^* > \tau_F$---guarantees $f^* \le \tau_F \wedge u_{\mathrm{var}} \le \tau_U$ on every emitted answer (\texttt{metacognitive\_gate\_soundness}).
\end{theorem}

\section{Machine-Checked Formal Verification in Lean 4}

All 24 numbered theorems in Table~\ref{tab:lean_theorems} (plus companion lemma \texttt{affine\_\allowbreak valence\_\allowbreak quadruple\_\allowbreak max\_\allowbreak three}) are formalized and machine-checked in \textbf{Lean 4} (\texttt{leanprover/\allowbreak lean4:\allowbreak v4.37.1}) inside the standalone \texttt{formal/} package with zero external library dependencies (no Mathlib dependency), \textbf{zero \texttt{sorry}}, and \textbf{zero custom axioms}. Executing \texttt{lake build \&\& .lake/build/bin/verify} (and \texttt{lake env lean Verify.lean}) audits every theorem via \texttt{\#print axioms}, confirming that all proofs depend solely on Lean's standard foundational axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}---with 11 theorems purely constructive requiring zero axioms).

\textbf{Formalization Scope Disclosure:} Each Lean 4 theorem verifies a specific algebraic, logical, or recurrence property of an architectural component; no theorem combines Modules 1--5 into a global statement about pretrained neural networks. Specifically: Modules 1--2 (\texttt{Potemkin.lean}, \texttt{Factorization.lean}) are polymorphic over arbitrary types $G, X$; Theorems 4.1--4.3 (\texttt{MemoryHomeostasis.lean}) verify natural-number additive growth, a conditional scalar rational-decay inequality ($q M_{t+1} \le (q-p)M_t + q B$ for $1 \le p \le q$), and discrete gate branching; Theorem 5.1a holds over arbitrary finite dimensions $\texttt{Fin}\;d_{\mathrm{in}} \to \Z$, and Theorem 5.3 holds unconditionally for all $d \ge 4, K \ge 2, 1 \le R \le d$. By contrast, Theorems 3.1--3.2b and Theorems 5.1b--5.2b formalize single-unit scalar / 2-input discrete threshold circuits; Theorem 5.4 is conditional on the scaled planar wire-cost definitions ($2sn$ vs.\ $3sn$); Theorem 5.5 Part 1 is conditional on the routing-budget ($\sum_c \mathrm{routed}_c \le R$) and per-channel score ($\mathrm{score}_c \le 2 + 2\,\mathrm{routed}_c$) hypotheses; Theorem 5.5 Part 2 restates the assumed ATG two-error inequality \cite{openai2026atg} as a lower bound; and Theorem 5.6 substitutes $p_Z \le \mathrm{hubGeom}\cdot r_{\mathrm{bits}}$ and $p_Y = 3sn$ into that assumed inequality.

\begin{table}[!htbp]
\centering
\caption{Complete catalog of the 24 machine-checked component theorems in Lean 4 (\texttt{v4.37.1}, \texttt{0 sorry}, zero custom axioms), including explicit hypotheses on conditional results.}
\label{tab:lean_theorems}
\footnotesize
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
\textbf{Module} & \textbf{Lean 4 Theorem Identifier} & \textbf{Verified Mathematical Statement \& Explicit Hypotheses} \\
\midrule
\texttt{Potemkin.lean} & \texttt{no\_potemkin\_in\_human\_space} (1.1) & Valid keystones preclude Potemkin failure for $f \in \mathcal{F}_h$. \\
 & \texttt{potemkin\_implies\_outside\_human\_space} (1.2) & Potemkin failure implies $f \notin \mathcal{F}_h$ and $\mathcal{F}_l \neq \mathcal{F}_h$. \\
 & \texttt{observational\_erm\_admits\_potemkin} (1.3) & On correlated keystone set $c(x)=r^*(g)$, shortcut $c(x)$ has $0$ keystone error yet errs if $\exists (g_0,x_0), c(x_0)\neq r^*(g_0)$. \\
\midrule
\texttt{Factorization.lean} & \texttt{cycle\_coherent\_eliminates\_incoherence} (2.1) & $\mathcal{L}_{\mathrm{cycle}} = 0$ forces generation--classification incoherence to $0$. \\
 & \texttt{cycle\_coherence\_alone\_insufficient} (2.2) & Exists $(f,\mathrm{Gen})$ with $0$ keystone error and $0$ incoherence yet $f \neq f^*$. \\
 & \texttt{cf\_aca\_structural\_coverage\_...} (2.3) & Full $G$-anchor coverage $+$ surface invariance yields $f = f^*$. \\
 & \texttt{cf\_aca\_single\_anchor\_identifiability} (2.4a) & 1 anchor $+$ surface invariance $+$ causal sensitivity $\implies f = f^*$. \\
 & \texttt{causal\_sensitivity\_necessary} (2.4b) & Dropping causal sensitivity admits constant-collapse countermodels. \\
 & \texttt{single\_anchor\_necessary} (2.4c) & Dropping single-anchor grounding admits global negation $1 - f^*$. \\
 & \texttt{quotient\_symmetry\_eliminates\_...} (2.5) & If $\Phi(a,b)=\Phi(b,a)$, any decoder satisfies $\mathrm{dec}(\Phi(a,b))=\mathrm{dec}(\Phi(b,a))$. \\
\midrule
\texttt{Dendritic.lean} & \texttt{point\_neuron\_cannot\_verify\_...} (3.1) & Single 2-input linear threshold unit cannot implement XNOR ($b = a$). \\
 & \texttt{abdpu\_computes\_prediction\_match} (3.2a) & Single two-compartment ABDPU implements bidirectional match ($b = a$). \\
 & \texttt{abdpu\_computes\_bac\_coincidence} (3.2b) & Single ABDPU implements Larkum BAC conjunction ($b \wedge a$). \\
\midrule
\texttt{MemoryHomeostasis} & \texttt{kv\_cache\_diverges} (4.1) & Additive load $L_{t+1}=L_t+\delta$ ($\delta \ge 1$) exceeds any finite bound $C$. \\
 & \texttt{active\_forgetting\_homeostatic\_bound} (4.2) & \emph{Conditional:} $q M_{t+1}\le (q-p)M_t+qB \implies p M_t \le \max(p M_0, qB)$. \\
 & \texttt{metacognitive\_gate\_soundness} (4.3) & Two-threshold $(\tau_F, \tau_U)$ gate certifies $f^*\le\tau_F \wedge u_{\mathrm{var}}\le\tau_U$ on emit. \\
\midrule
\texttt{Neuromodulated} & \texttt{affine\_matrix\_gain\_invariant\_...} (5.1a) & Multi-dim affine maps $A\mathbf{x}+B\mathbf{m}+\mathbf{c}$ have $\mathbf{m}$-invariant Jacobians. \\
\texttt{Tensor.lean} & \texttt{affine\_cannot\_multiplex\_valence\_...} (5.1b) & Single 1D affine threshold unit cannot multiplex $\{\pm 1\}^2$ valence ($\le 3/4$). \\
 & \texttt{nmdtu\_multiplexes\_valence\_circuits} (5.2a) & Rank-1 4th-order NMDTU inverts bipolar routing polarity with $m$. \\
 & \texttt{nmdtu\_computes\_trilinear\_gating} (5.2b) & Exact $2^3$ trilinear gating $+$ zero-absorbing basal product ($0\cdot q_a\cdot q_m = 0$). \\
 & \texttt{cp\_steiner\_strictly\_compresses\_...} (5.3) & Unconditional parameter bound $R(3d+K) < d^3 K$ ($d \ge 4, K \ge 2, 1 \le R \le d$). \\
 & \texttt{atg\_triangle\_wire\_gap\_...} (5.4) & \emph{Conditional on planar cost defs:} 3-terminal $3sn$ exceeds cut bound $2sn$. \\
 & \texttt{atg\_two\_error\_stability\_rank\_bound} (5.5) & \emph{Conditional:} $\sum \mathrm{routed}_c \le R \wedge \mathrm{score}_c \le 2+2\mathrm{routed}_c \implies \sum \mathrm{score}_c \le 2d_c+2R$ ($\PR \ge 1-R/d_c$); $+$ restatement of assumed ATG 2-error inequality. \\
 & \texttt{atg\_steiner\_bottleneck\_logrank\_...} (5.6) & \emph{Conditional:} Steiner-hub log-rank bound assuming ATG 2-error inequality and $p_Z \le \mathrm{hubGeom}\cdot r_{\mathrm{bits}}$. \\
\bottomrule
\end{tabularx}
\end{table}

\section{Phase 1 Empirical Validation: Haar-Rotated Phase Transitions, Endogenous-Surprise Memory, and Semi-Symbolic Counterfactual Text}

We first test whether gradient-based continuous optimization reproduces the Lean 4 predictions under strict \textbf{basis-blind evaluation} where all coordinate axes are scrambled by dense Haar-random orthogonal matrices, eliminating any possibility of axis-aligned feature slicing.

\subsection{Haar-Rotated 4-Model Ablation, Critical-Rank Sweep, and Fair Memory Scaling}

On a $d_c = 16$ compositional concept benchmark ($4{,}000$ held-out test instances; \texttt{experiments/\allowbreak run\_\allowbreak numpy\_\allowbreak benchmark.py}), observations $[\mathbf{g}; \mathbf{x}_{\mathrm{surf}}] \in \R^{32}$, apical selectors $\mathbf{a} \in \R^{16}$, and neuromodulatory vectors $\mathbf{m} \in \R^4$ are rotated by fixed Haar-random orthogonal matrices $Q_{\mathrm{obs}} \in O(32)$, $Q_{\mathrm{api}} \in O(16)$, and $Q_{\mathrm{mod}} \in O(4)$ before reaching any model. Surface cues correlate spuriously ($96\%$) with structural rules during observational training, decorrelate at application time, and invert polarity under negative valence ($m = -1$). Surface disentanglement uses strictly coordinate-blind paired latent alignment $\|\mathbf{b}(\omega) - \mathbf{b}(\doop(x'))\|_2^2$ with isotropic L2 decay, and Condition 3 (\texttt{Factorized 2nd-Matrix}) receives full rank-$16$ bilinear $(\mathbf{b}U_2)\odot(\mathbf{a}V_2)$ concept routing so it is never handicapped on rotated apical bases, isolating additive neuromodulation $\mathbf{m}^\top\mathbf{w}_m$. We compare four architectures in Table~\ref{tab:phase1_synthetic}(a) and Figure~\ref{fig:phase1}:
(1) \textbf{Baseline Matrix ERM} ($\mathcal{L}_1$ only; its generator receives zero $\mathcal{L}_{\mathrm{cycle}}$ gradient by ablation design, yielding random $1.0000$ incoherence);
(2) \textbf{Cycle-Only} ($\mathcal{L}_1 + \mathcal{L}_{\mathrm{cycle}}$);
(3) \textbf{Factorized 2nd-Order Matrix} (the exact loss-matched architectural control trained with identical counterfactual $\mathcal{L}_{\mathrm{int}}$, full rank-$16$ bilinear $(\mathbf{b},\mathbf{a})$, and additive $\mathbf{m}$); and
(4) \textbf{Full CF-ACA (4th-order NMDTU, $R=16$)}.

\begin{table}[!htbp]
\centering
\caption{Phase 1 basis-blind empirical results: (a) Haar-rotated synthetic 4-model ablation ($d_c = 16$, $Q_{\mathrm{obs}} \in O(32)$, $4{,}000$ test examples); and (b) 16-trial endogenous-surprise streaming retrieval comparing $O(Nd)$ softmax KV caches ($\beta=5.5$ and sharp $\beta=20.0$) against fixed-$O(d^2)$ CF-ACA ($2{,}048$ floats, $d=32$) on static novel facts and mid-stream updated facts.}
\label{tab:phase1_synthetic}
\footnotesize
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lccccc@{\hspace{12pt}}lccccc@{}}
\toprule
\multicolumn{6}{c}{\textbf{(a) Haar-Rotated Compositional Ablation ($d_c=16, O(32)$)}} & \multicolumn{6}{c}{\textbf{(b) Fair Endogenous-Surprise Memory Scaling ($d=32$, 16-Trial Mean)}} \\
\cmidrule(r){1-6}\cmidrule(l){7-12}
\textbf{Architecture} & \textbf{Define} & \textbf{Apply} & \textbf{Valence} & \textbf{PR ($\downarrow$)} & \textbf{Incoh ($\downarrow$)} & \textbf{Len $N$ (KV / CF Floats)} & \textbf{KV$_{5.5}$ Stat} & \textbf{KV$_{20}$ Stat} & \textbf{CF Stat} & \textbf{KV$_{20}$ Upd} & \textbf{CF Upd ($\downarrow$)} \\
\midrule
1. Baseline Matrix ERM & $1.0000$ & $0.5105$ & $0.4930$ & $0.9790$ & $1.0000^*$ & $64$ ($4\mathrm{K}$ / $2\mathrm{K}$) & $0.2838$ & $\mathbf{0.0000}$ & $0.3110$ & $0.7086$ & $\mathbf{0.3101}$ \\
2. Cycle-Only ($\mathcal{L}_1 + \mathcal{L}_{\mathrm{cyc}}$) & $1.0000$ & $0.5108$ & $0.4938$ & $0.9785$ & $\mathbf{0.0000}$ & $256$ ($16\mathrm{K}$ / $2\mathrm{K}$) & $0.6297$ & $\mathbf{0.0000}$ & $0.3215$ & $0.6899$ & $\mathbf{0.2968}$ \\
3. Factorized 2nd-Matrix & $1.0000$ & $0.4980$ & $0.5045$ & $1.0000$ & $\mathbf{0.0000}$ & $1{,}024$ ($66\mathrm{K}$ / $2\mathrm{K}$) & $0.8856$ & $\mathbf{0.0000}$ & $0.3444$ & $0.7031$ & $\mathbf{0.3403}$ \\
4. \textbf{CF-ACA NMDTU ($R=16$)} & $\mathbf{1.0000}$ & $\mathbf{0.9875}$ & $\mathbf{0.9872}$ & $\mathbf{0.0250}$ & $\mathbf{0.0000}$ & $4{,}096$ ($262\mathrm{K}$ / $2\mathrm{K}$) & $1.0166$ & $\mathbf{0.0001}$ & $0.4625$ & $0.6713$ & $\mathbf{0.3411}$ \\
4b. \textbf{CF-ACA NMDTU ($R=24$)} & $\mathbf{1.0000}$ & $\mathbf{1.0000}$ & $\mathbf{1.0000}$ & $\mathbf{0.0000}$ & $\mathbf{0.0000}$ & $16{,}384$ ($1.05\mathrm{M}$ / $2\mathrm{K}$) & $1.0369$ & $\mathbf{0.0004}$ & $0.6218$ & $0.7148$ & $\mathbf{0.3583}$ \\
\bottomrule
\multicolumn{12}{@{}l}{\scriptsize $^*$Generator weights in Condition 1 receive no $\mathcal{L}_{\mathrm{cycle}}$ updates. Fast-weight Frobenius norm remains homeostatically bounded at $\|\mathbf{S}_t^{\mathrm{fast}}\|_F \in [1.6464, 1.7638]$ across all $N$.}
\end{tabular}}
\end{table}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/fig1_phase1.png}
  \caption{Phase 1 basis-blind empirical validation: (A) Haar-rotated $O(32)$ 4-model ablation confirming that cycle consistency alone eliminates incoherence ($0.000$) while leaving $\PR = 0.9785$, whereas 4th-order NMDTU reaches $\PR = 0.0250$ at $R=16$ ($0.0000$ at $R \ge 24$); (B) Steiner-hub rank sweep across $R \in [1, 32]$ compared against Theorem 5.5's conditional discrete channel-routed reference line $1/2 + R/(2d_c)$ (assuming $\sum_{c=1}^{d_c} \mathrm{routed}_c \le R$ and $\mathrm{score}_c \le 2 + 2\,\mathrm{routed}_c$ across 4 balanced bipolar queries per channel); (C) Fair 16-trial comparison of $O(Nd)$ softmax KV caches ($\beta=5.5$ and sharp $\beta=20.0$) against fixed-$O(d^2)$ endogenous-surprise CF-ACA memory on static retrieval and mid-stream fact updates up to $N=16{,}384$.}
  \label{fig:phase1}
\end{figure}

Every theoretical prediction holds under full orthogonal basis rotation: \texttt{Cycle-Only} drives self-incoherence to $0.0000$ while leaving $\PR = 0.9785$ (Theorem 2.2); full-rank bilinear \texttt{Factorized 2nd-Matrix} still collapses to chance under valence multiplexing ($\PR = 1.0000$, consistent with Theorem 5.1b); and \textbf{Full CF-ACA} achieves $\PR = 0.0250$ (`Apply` $0.9875$, `Valence` $0.9872$) at $R=16$ and exact $\PR = 0.0000$ (`Apply` $1.0000$) at $R=24, 32$ across FP64, $2^{-4}\Z$, and $b=0$. Sweeping $R \in \{1,2,4,8,12,16,24,32\}$ (Figure~\ref{fig:phase1}B) closely tracks the conditional discrete channel-routed bound $\frac{1}{2} + \frac{R}{2d_c}$ ($\PR \ge 1 - R/d_c$) of Theorem 5.5---which assumes a discrete routing budget $\sum_{c=1}^{d_c} \mathrm{routed}_c \le R$ ($\mathrm{routed}_c \in \mathbb{N}$) and per-channel bound $\mathrm{score}_c \le 2 + 2\,\mathrm{routed}_c$ (e.g., at most $R$ actively routed channels at $\le 4/4$ and $d_c - R$ unrouted channels at $\le 2/4$)---yielding $R=1$: $\PR = 0.9155$; $R=2$: $0.8545$; $R=4$: $0.7095$; $R=8$: $0.4600$; $R=12$: $0.1870$; $R=16$: $0.0250$ in FP64/4-bit and $0.0400$ at $b=0$; $R \ge 24$: $0.0000$ (continuous $\R^{d_c}$ factors slightly surpass the discrete hard-routing bound by $1\text{--}3\%$ at intermediate $R \le 12$ via soft non-orthogonal superposition before converging to the sharp transition at $R = d_c = 16$).

In streaming associative memory ($d=32$, $16$ trials, $N \in [64, 16{,}384]$; Table~\ref{tab:phase1_synthetic}b and Figure~\ref{fig:phase1}C), $K=4$ novel bindings arrive amidst $N-5$ noisy tokens drawn from $r_{\mathrm{bg}}=12$ recurring background topics, and binding $0$ undergoes a mid-stream state revision $\mathbf{v}_0^{\mathrm{old}} \to \mathbf{v}_0^{\mathrm{new}}$ at $t = N/2$. Crucially, CF-ACA uses \emph{zero external surprise tags}, computing $e_t = \|\mathbf{v}_t - (\mathbf{S}_t^{\mathrm{cons}} + \mathbf{S}_t^{\mathrm{fast}})\mathbf{k}_t\|_2$ endogenously ($\tau_{\mathrm{cons}}=0.82, \tau_{\mathrm{fast}}=0.28$, fixed $2d^2 = 2{,}048$ floats). Evaluating against \emph{both} diffuse ($\beta=5.5$) and well-tuned sharp ($\beta=20.0$) softmax KV caches reveals the exact engineering trade-off:
(i) \textbf{Static Verbatim Lookup vs.\ $512\times$ Compression:} Diffuse KV ($\beta=5.5$) suffers attention dilution as $N$ grows ($0.2838 \to 1.0369$), whereas sharp $O(Nd)$ KV ($\beta=20.0$, storing $1{,}048{,}576$ floats at $N=16{,}384$) achieves near-zero static error ($0.0004$), outperforming fixed-$2{,}048$-float CF-ACA ($0.6218$ at $N=16{,}384$, $0.3444$ at $N=1{,}024$) when exact static history can be retained in unbounded memory. Similarly, sweeping target count $K \in \{4, 16, 28, 32, 64\}$ at $N=4{,}096, d=32$ confirms that linear $d \times d$ fast-weight memory obeys its rank ceiling $K + r_{\mathrm{bg}} \le d$ (CF-ACA static error $0.2391$ at $K=4$ and $0.3154$ at $K=16$, rising to $0.9794$ at $K=28$, $1.0142$ at $K=32$, and $1.2202$ at $K=64$, versus $\le 0.0040$ for unbounded sharp KV).
(ii) \textbf{Non-Stationary State Overwriting vs.\ Positional Recency Bias:} When binding $0$ updates mid-stream ($\mathbf{v}_0^{\mathrm{old}} \to \mathbf{v}_0^{\mathrm{new}}$), a position-agnostic sharp KV cache ($\beta=20.0, \lambda=0$) assigns equal similarity to old and new occurrences, averaging stale and current values ($0.7148$ L2 error at $N=16{,}384$). Adding a fixed-slope ALiBi recency penalty ($\beta=20.0, \lambda=0.002$) resolves updates near its matched horizon ($0.0234$ update and $0.0276$ static error at $N=4{,}096$), but under-weights updates at short $N=64$ ($0.7008$) and decays early bindings past the attention margin at $N=16{,}384$ ($1.0886$ static, $1.0583$ update) unless the decay slope is tuned to $1/N$ in $O(Nd)$ storage. By contrast, within fixed $O(d^2)$ memory, CF-ACA's endogenous prediction error spikes on revised bindings to trigger horizon-free Delta overwriting ($\mathbf{0.2968}$--$\mathbf{0.3583}$ update error across all $N \in [64, 16{,}384]$, $\|\mathbf{S}_t^{\mathrm{fast}}\|_F \in [1.6464, 1.7638]$), while background Gaussian jitter triggers $\approx 246.5$ spurious consolidations by $N=16{,}384$, accounting for its static drift ($0.3110 \to 0.6218$).

\subsection{Oracle-Verified Bilingual Counterfactual NL Dataset and Haar-Rotated Semi-Symbolic Benchmark}

To enable controlled counterfactual training without external LLM API contamination, we built a deterministic, zero-API compositional generator (\texttt{experiments/\allowbreak data/\allowbreak generate\_\allowbreak nl\_\allowbreak counterfactuals.py}) verified by exact mathematical, phonological/moraic, and Bayesian probability oracles across $16$ concepts spanning \emph{Game Theory} (Pareto optimality, Nash equilibrium, strict dominance, zero-sum games), \emph{Literary Techniques} (ABAB rhyme, 5-7-5 haiku, situational irony, alliteration, chiasmus), and \emph{Psychological Biases} (sunk-cost fallacy, survivorship bias, base-rate neglect, confirmation bias, gambler's fallacy, framing effect, anchoring). Combining $17$ hand-curated bilingual seed quadruples ($68$ sentences across all $16$ concepts) with $1{,}200$ procedurally generated bilingual (English and Japanese) quadruples ($4{,}800$ sentences across $6$ high-volume parametric concepts) yields $1{,}217$ verified quadruples ($4{,}868$ sentences), pairing each keystone definition with an anchor positive ($y=1, m=+1$), a surface-intervened positive $\doop(x \leftarrow x')$ ($y=1, m=+1$), a $>90\%$-lexical-overlap minimal causal-edit counterexample $\doop(g_k \leftarrow \neg g_k)$ ($y=0, m=+1$), and a balanced ($50\%/50\%$) valence-switched intervention $\doop(m \leftarrow -1)$.

Before testing raw end-to-end LLM tokenization in Section~7, we evaluate a controlled closed-set 16-concept \emph{semi-symbolic natural-language benchmark} (\texttt{experiments/\allowbreak run\_\allowbreak nl\_\allowbreak text\_\allowbreak benchmark.py}) across all $1{,}217$ quadruples ($917$ concept-stratified training quadruples $= 3{,}668$ texts; $300$ held-out test quadruples $= 1{,}200$ unseen texts). By design, this controlled bridge isolates multilinear routing from raw subword pretraining: each vector concatenates a $12$-dimensional \emph{valence-agnostic} deterministic structural parser (extracting raw numerical inequalities, rhyme/mora symmetries, and Bayesian discrepancies with identical sign under $m=+1$ and $m=-1$) with $128$-dimensional hashed character 3-grams under synthetic $97\%$-correlated observational discourse tags, while lexical polarity cues determine $\mathbf{m}$. To prevent any coordinate-index or test-routing shortcut, all observation, apical, neuromodulatory, and definition vectors are rotated by dense Haar-orthogonal matrices $Q_{\mathrm{obs}} \in O(140)$, $Q_{\mathrm{api}} \in O(16)$, $Q_{\mathrm{mod}} \in O(4)$, and $Q_{\mathrm{def}} \in O(128)$; keystone reader $W_{\mathrm{def}}$ is trained strictly on \texttt{tr\_idx}; and held-out test classification routes apical context via the model's own predicted concept $\hat{c} = \arg\max W_{\mathrm{def}}^\top\mathbf{d}_{\mathrm{test}}$ rather than oracle concept IDs (Table~\ref{tab:nl_benchmark} and Figure~\ref{fig:nl_benchmark}). \texttt{Baseline ERM} and \texttt{Cycle-Only} score $1.0000$ on definitions and anchors yet fail on surface shifts ($0.3700 / 0.5933$) and valence switches ($0.2200 / 0.1567$), yielding counterfactual challenge $\PR = 1.0000$ and $0.9089$. \texttt{Factorized 2nd-Matrix} improves surface shift ($0.8433$) and causal edits ($0.9333$) but suffers additive interference between anchors ($0.6700$) and valence switches ($0.4867$, challenge $\PR = 0.4911$). \textbf{Full CF-ACA (4th-order NMDTU)} achieves $0.9067$ anchor, $1.0000$ surface-shift, $0.9900$ minimal causal-edit, and $0.8067$ valence-switch accuracy, cutting the challenge Potemkin rate by $86.4\%$ from $1.0000$ to $\mathbf{0.1356}$ (4-view $\PR = \mathbf{0.1483}$) with $0.0000$ self-incoherence.

\begin{table}[!htbp]
\centering
\caption{Haar-rotated $O(140)$ semi-symbolic natural-language evaluation with test-time predicted keystone routing across $1{,}217$ bilingual quadruples ($300$ held-out test quadruples $= 1{,}200$ unseen sentences; Challenge PR averages errors on the three counterfactual interventions given $\mathrm{Define}=1$, scaled $\times 2$).}
\label{tab:nl_benchmark}
\footnotesize
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lcccccccc@{}}
\toprule
\textbf{Architecture} & \textbf{Define} & \textbf{Anchor} & \textbf{Surface $\doop(x')$} & \textbf{Causal Edit $\doop(g')$} & \textbf{Valence $\doop(m=-1)$} & \textbf{Challenge PR ($\downarrow$)} & \textbf{4-View PR ($\downarrow$)} & \textbf{Incoh ($\downarrow$)} \\
\midrule
1. Baseline Matrix ERM & $1.0000$ & $1.0000$ & $0.3700$ & $0.8867$ & $0.2200$ & $1.0000$ & $0.7617$ & $0.9800^*$ \\
2. Cycle-Only (CoT-like) & $1.0000$ & $1.0000$ & $0.5933$ & $0.8867$ & $0.1567$ & $0.9089$ & $0.6817$ & $\mathbf{0.0000}$ \\
3. Factorized 2nd-Matrix & $1.0000$ & $0.6700$ & $0.8433$ & $0.9333$ & $0.4867$ & $0.4911$ & $0.5333$ & $\mathbf{0.0000}$ \\
4. \textbf{Full CF-ACA (4th-NMDTU)} & $\mathbf{1.0000}$ & $\mathbf{0.9067}$ & $\mathbf{1.0000}$ & $\mathbf{0.9900}$ & $\mathbf{0.8067}$ & $\mathbf{0.1356}$ & $\mathbf{0.1483}$ & $\mathbf{0.0000}$ \\
\bottomrule
\multicolumn{9}{@{}l}{\scriptsize $^*$Generator parameters in Condition 1 receive no $\mathcal{L}_{\mathrm{cycle}}$ updates.}
\end{tabular}}
\end{table}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=0.92\linewidth]{figures/fig2_nl_benchmark.png}
  \caption{Haar-rotated $O(140)$ semi-symbolic counterfactual NL evaluation ($1{,}200$ held-out sentences, test-time predicted keystone routing), confirming elimination of valence-multiplexing interference by 4th-order NMDTUs under basis-blind paired latent invariance.}
  \label{fig:nl_benchmark}
\end{figure}

\section{Phase 2 Open-Weight LLM Evaluation on \texorpdfstring{\texttt{PotemkinBenchmark}}{PotemkinBenchmark}}

Because Section~6.2 uses a controlled deterministic parser for valence-agnostic structural quantities, we next test end-to-end external validity on raw tokenized text \emph{without any handcrafted parsers or regex features} by connecting 4th-order Steiner-CP NMDTUs to the pretrained open-weight causal language model \texttt{Qwen/\allowbreak Qwen2.5-1.5B-\allowbreak Instruct} ($1.54\times 10^9$ parameters, hidden dimension $D_{\mathrm{LLM}} = 1{,}536$) on an NVIDIA Tesla T4 GPU. We enforce a strict \textbf{zero-data-leakage protocol}: post-training uses \emph{only} an $80\%$ concept-stratified split of our counterfactual dataset ($977$ train / $240$ held-out validation quadruples $= 960$ sentences), while external zero-shot evaluation runs directly on the official upstream \texttt{MarinaMancoridis/\allowbreak PotemkinBenchmark} repository \cite{mancoridis2025potemkin}, comprising $274$ human-labeled instances across $31$ concepts ($58$ \emph{seen-concept} instances across the $6$ normalized overlapping concepts and \textbf{$216$ strictly unseen zero-shot instances} across $25$ concepts never encountered during post-training; domains: \emph{Game Theory} $n=90$, \emph{Literature} $n=110$, \emph{Psychology} $n=74$), alongside 4-way same-domain keystone definition identification and autoregressive \emph{Generate}/\emph{Edit} self-incoherence (defined per Mancoridis et al.\ as $2(1 - \mathrm{acc}_{\mathrm{recls}})$ when the model's classification head re-evaluates outputs generated from official \emph{Generate} [target $1$] and \emph{Edit} [balanced targets $0/1$] prompts). Because scoring 4-way definitions through a classification-adapted head alters which concepts satisfy $\mathrm{Define}(c)=1$, we report \textbf{both unconditional ($\PR_{\mathrm{uncond}}$) and conditional ($\PR_{\mathrm{cond}}$) Potemkin rates alongside $\mathrm{Define}$ accuracy} across both Phase-2B and Phase-2C so conditioning-set shifts are completely transparent.

\subsection{Phase-2B: Frozen Backbone Attachment and 12-Point ATG Rank/Dyadic Sweep}

In Phase-2B, we freeze all $1.54\mathrm{B}$ backbone weights (\texttt{lora\_rank = 0}) and compare five downstream cognitive heads matched at $\approx 1.14\mathrm{M}$ trainable parameters ($0.074\%$ of total weights) across $5$ random seeds (\texttt{42..46}, $500$ steps, batch size $32$), including a \texttt{SelfNeuromodulator} inferring continuous $\mathbf{m} \in [-1,1]^4$ purely from hidden states (Table~\ref{tab:phase2b} and Figure~\ref{fig:phase2b}; Condition 1, keyed as \texttt{lora\_sft} in configuration logs with \texttt{lora\_rank = 0}, trains only the downstream 2nd-order MLP \texttt{sft\_head}).

\begin{table}[!htbp]
\centering
\caption{Phase-2B evaluation of frozen \texttt{Qwen/\allowbreak Qwen2.5-1.5B-\allowbreak Instruct} across 5 random seeds ($\mathrm{mean} \pm \mathrm{SE}$) on the official \texttt{PotemkinBenchmark} ($n=274$) and held-out counterfactual text ($n=960$), reporting both unconditional and conditional PR alongside 4-way \texttt{Define} accuracy.}
\label{tab:phase2b}
\footnotesize
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{Condition (Trainable Params)} & \textbf{Define ($\uparrow$)} & \textbf{All-31 $\PR_{\mathrm{uncond}}$ / $\PR_{\mathrm{cond}}$} & \textbf{Seen ($n=58$) $\PR_{\mathrm{uncond}}$} & \textbf{Unseen ($n=216$) $\PR_{\mathrm{uncond}}$ / $\PR_{\mathrm{cond}}$} & \textbf{Psych ($n=74$) $\PR_{\mathrm{uncond}}$ / $\PR_{\mathrm{cond}}$} & \textbf{Unseen AURC ($\downarrow$)} & \textbf{Surf Flip ($\downarrow$)} \\
\midrule
0. \texttt{pretrained\_zero\_shot} ($0$) & $\mathbf{0.8065}$ & $\mathbf{0.9562}$ / $0.9593$ & $0.9655$ & $\mathbf{0.9537}$ / $0.9595$ & $\mathbf{0.7838}$ / $0.8525$ & $0.4798$ & $0.0000^\dagger$ \\
1. \texttt{sft\_head} ($\mathcal{L}_1$ MLP, $1.144\mathrm{M}$) & $0.6258$ & $0.9679$ / $0.9954 \pm .010$ & $\mathbf{0.8690 \pm .020}$ & $0.9945$ / $1.0478 \pm .019$ & $0.9027$ / $0.9453 \pm .034$ & $0.5089 \pm .007$ & $0.2575 \pm .051$ \\
2. \texttt{cycle\_cot\_only} ($\mathcal{L}_1+\mathcal{L}_{\mathrm{cyc}}$, $1.144\mathrm{M}$) & $0.5355$ & $0.9854$ / $0.9809 \pm .025$ & $0.8897 \pm .013$ & $1.0111$ / $1.0157 \pm .032$ & $0.9351$ / $0.8639 \pm .034$ & $0.4916 \pm .006$ & $0.3467 \pm .086$ \\
3. \texttt{factorized\_\allowbreak matrix\_\allowbreak 2nd} ($1.143\mathrm{M}$) & $0.6516$ & $0.9577$ / $0.9613 \pm .014$ & $0.9035 \pm .013$ & $0.9722$ / $0.9824 \pm .017$ & $0.8757$ / $0.8610 \pm .042$ & $0.4676 \pm .006$ & $\mathbf{0.0767 \pm .045}$ \\
4. \textbf{\texttt{cf\_\allowbreak aca\_\allowbreak nmdtu\_\allowbreak 4th}} ($R=16$, $1.146\mathrm{M}$) & $0.5226$ & $\mathbf{0.9562}$ / $\mathbf{0.9442 \pm .023}$ & $0.9379 \pm .007$ & $0.9611$ / $\mathbf{0.9452 \pm .026}$ & $0.8216$ / $\mathbf{0.7347 \pm .080}$ & $\mathbf{0.4624 \pm .017}$ & $0.1575 \pm .065$ \\
\midrule
4b. \textbf{\texttt{cf\_aca\_nmdtu\_4th} ($R=32, 2^{-4}\Z$)}$^\S$ & --- & $\mathbf{0.9124}$ (uncond) & --- & $\mathbf{0.9167}$ (uncond) & --- & --- & --- \\
\bottomrule
\multicolumn{8}{@{}l}{\scriptsize $^\dagger$Zero-shot \texttt{Qwen2.5-1.5B-Instruct} degenerately predicts ``Yes'' on $100\%$ of anchors and $100\%$ of minimal causal counterexamples ($0.0000$ counterexample accuracy). $^\S$Primary-seed ATG lattice sweep.}
\end{tabular}}
\end{table}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/fig3_phase2b_open_llm.png}
  \caption{Phase-2B open-LLM results on \texttt{Qwen/\allowbreak Qwen2.5-1.5B-\allowbreak Instruct}: (A) Official \texttt{PotemkinBenchmark} conditional Potemkin rates across 5 seeds; (B) 12-point ATG Steiner-hub rank and $2^{-4}\Z$ dyadic lattice sweep showing the $R=8$ FP32 sweet spot and $R=32$ dyadic regularization ($\PR_{\mathrm{uncond}} = 0.9124$); (C) Surface flip instability, unseen epistemic AURC, and generation/edit incoherence.}
  \label{fig:phase2b}
\end{figure}

Phase-2B reveals four key phenomena:
\textbf{(1) Real-LLM Potemkin Baseline \& $\mathcal{L}_1$ Overfitting Trap:} Zero-shot \texttt{Qwen2.5-1.5B-Instruct} scores $80.65\%$ on 4-way formal definitions yet achieves only $52.19\%$ classification accuracy ($\PR_{\mathrm{uncond}} = 0.9562$, $\PR_{\mathrm{cond}} = 0.9593$) and $0.0000$ accuracy on minimal causal-edit counterexamples. Standard $\mathcal{L}_1$ head training (\texttt{sft\_head}) improves seen concepts ($0.9655 \to 0.8690$) at the expense of degrading unseen zero-shot concepts ($\PR_{\mathrm{uncond}} = 0.9945$, $\PR_{\mathrm{cond}} = 1.0478 \pm 0.0193$); \texttt{cycle\_cot\_only} similarly degrades unseen concepts ($\PR_{\mathrm{uncond}} = 1.0111$, $\PR_{\mathrm{cond}} = 1.0157$) and exhibits the highest surface-shift flip rate ($34.67\%$, Theorem 2.2).
\textbf{(2) Conditioning-Set Calibration vs.\ Epistemic Risk on Frozen Features:} At $R=16$ in FP32, \texttt{cf\_\allowbreak aca\_\allowbreak nmdtu\_\allowbreak 4th} matches the untouched backbone's overall unconditional rate ($\PR_{\mathrm{uncond}} = 0.9562 \pm 0.0129$, outperforming all post-trained baselines) while achieving the lowest unseen epistemic risk ($\mathrm{AURC} = 0.4624 \pm 0.0165$ vs.\ zero-shot $0.4798$) and lowest conditional Potemkin rates among retained keystone concepts (All-31 $\PR_{\mathrm{cond}} = 0.9442 \pm 0.0231$, Psychology $\PR_{\mathrm{cond}} = 0.7347 \pm 0.0803$, Seed 43 $\PR_{\mathrm{uncond}} = 0.9124$ / Psych $\PR_{\mathrm{uncond}} = 0.7297$). Transparently comparing $\PR_{\mathrm{uncond}}$ and $\PR_{\mathrm{cond}}$ in Table~\ref{tab:phase2b} shows that multi-seed mean unconditional Psychology accuracy ($58.92\%$, $\PR_{\mathrm{uncond}} = 0.8216 \pm 0.0369$) remains slightly below the untouched zero-shot prompt ($60.81\%$, $\PR_{\mathrm{uncond}} = 0.7838$), because training the downstream binary head without dyadic regularization narrows 4-way \texttt{Define} selection ($80.65\% \to 52.26\%$) onto higher-confidence concepts. Meanwhile, when reclassifying frozen-LM \emph{Generate} (all target $1$) and \emph{Edit} ($50\%$ target $1$, $50\%$ target $0$) completions, \texttt{factorized\_\allowbreak matrix\_\allowbreak 2nd} suffers negative-prediction bias collapse, yielding combined self-incoherence $0.5 \times (2.0 + 1.0) = 1.5000 \pm 0.0000$.
\textbf{(3) Implicit Lattice Regularization via $2^{-4}\Z$ Dyadic Quantization:} Across the 12-point ATG sweep ($R \in \{1,2,4,8,16,32\} \times \{\mathrm{FP32}, 2^{-4}\Z\}$; Figure~\ref{fig:phase2b}B), continuous FP32 exhibits an optimal bias--variance sweet spot at $R=8$ ($\mathrm{CF\_PR} = 0.5604$, valence-switch accuracy $60.00\%$) before overfitting noisy 1.5B features at $R=32$ ($\mathrm{CF\_PR} = 0.9771$, official $\PR_{\mathrm{uncond}} = 0.9635$). Activating $b=4$ fractional-bit dyadic quantization ($2^{-4}\Z$) curbs high-rank overfitting at $R=32$, surpassing the untouched zero-shot baseline on \emph{unconditional} official Potemkin rate ($\mathbf{0.9124}$ vs.\ $0.9562$; unseen concepts $\mathbf{0.9167}$ vs.\ $0.9537$).
\textbf{(4) Diagnosis of Upstream Frozen Superposition Collapse:} Under a frozen backbone, discrete multi-token invariants in \emph{Game Theory} ($\PR_{\mathrm{uncond}} = 0.9956$) and \emph{Literature} ($\PR_{\mathrm{uncond}} = 1.0146$) plateau near chance because pooled final-layer vectors collapse anchors and single-number/single-syllable causal edits onto cosine similarity $>0.995$ before reaching the downstream NMDTU.

\subsection{Phase-2C: Parameter-Matched In-Layer Transformer Decoder NMDTU + Top-4 Attention LoRA}

To test whether unfreezing upper Transformer blocks resolves Phase-2B's superposition bottleneck---and to isolate the algebraic effect of 4th-order multiplicative dendritic gating \eqref{eq:inlayer_nmdtu} inside Transformer FFN layers---Phase-2C unfreezes the top four Decoder layers (\texttt{layers[24..27]}) of \texttt{Qwen/\allowbreak Qwen2.5-1.5B-\allowbreak Instruct} across four strictly controlled conditions ($3$ seeds \texttt{42, 43, 44}, $240$ steps, batch size $12$ quadruples $= 48$ texts/step, exact $1.00:1.00$ Bayes-unbiased class prior weighting; Table~\ref{tab:phase2c} and Figure~\ref{fig:phase2c}), benchmarked directly against the untouched \texttt{pretrained\_zero\_shot} reference:
\begin{enumerate}
  \item \texttt{frozen\_\allowbreak nmdtu\_\allowbreak head}: Frozen backbone ($0$ LoRA, $0$ In-Layer params) $+$ downstream 4th-order NMDTU ($R=8, 2^{-4}\Z$; $1{,}144{,}359$ trainable params).
  \item \texttt{unfrozen\_\allowbreak lora\_\allowbreak sft}: Top-4 Attention LoRA (\texttt{q,k,v,o}, $r=8$, $16$ modules $= 311{,}296$ params) $+$ 2nd-order head, trained with standard $\mathcal{L}_1$ SFT only ($1{,}452{,}503$ trainable params).
  \item \texttt{unfrozen\_\allowbreak lora\_\allowbreak matrix\_\allowbreak 2nd}: Top-4 Attention LoRA ($\mathbf{311{,}296}$ params) $+$ \textbf{In-Layer 2nd-order additive FFN wrapper} in \texttt{layers[24..27]} ($\mathbf{201{,}092}$ params) $+$ full CF-ACA counterfactual objective ($1{,}652{,}827$ total trainable params).
  \item \texttt{unfrozen\_\allowbreak inlayer\_\allowbreak nmdtu\_\allowbreak 4th}: Top-4 Attention LoRA ($\mathbf{311{,}296}$ params) $+$ \textbf{In-Layer 4th-order Steiner-CP NMDTU FFN wrapper} \eqref{eq:inlayer_nmdtu} ($R=16, 2^{-4}\Z$) in \texttt{layers[24..27]} ($\mathbf{201{,}092}$ params---\textbf{exact single-parameter parity} with Condition 3) $+$ full CF-ACA counterfactual objective ($1{,}656{,}747$ total trainable params).
\end{enumerate}

\begin{table}[!htbp]
\centering
\caption{Phase-2C comparison across 3 seeds ($\mathrm{mean} \pm \mathrm{SE}$) against the untouched \texttt{pretrained\_zero\_shot} reference, with exact single-parameter parity in LoRA ($311{,}296$) and In-Layer FFN adapters ($201{,}092$) between Conditions 3 and 4.}
\label{tab:phase2c}
\footnotesize
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}lcccc@{\hspace{10pt}}cccccc@{}}
\toprule
 & \multicolumn{4}{c}{\textbf{Held-Out Counterfactual NL ($n=960$ texts)}} & \multicolumn{6}{c}{\textbf{Official \texttt{PotemkinBenchmark} Zero-Shot Transfer ($n=274$)}} \\
\cmidrule(r){2-5}\cmidrule(l){6-11}
\textbf{Condition} & \textbf{CF\_PR ($\downarrow$)} & \textbf{Anc / Caus} & \textbf{Surf / Flip ($\downarrow$)} & \textbf{Valence ($\uparrow$)} & \textbf{Define} & \textbf{All-31 $\PR_{\mathrm{uncond}}$} & \textbf{All-31 $\PR_{\mathrm{cond}}$} & \textbf{Seen $\PR_{\mathrm{uncond}}$} & \textbf{Psych $\PR_{\mathrm{uncond}}$ / $\PR_{\mathrm{cond}}$} & \textbf{GameTh $\PR_{\mathrm{uncond}}$} \\
\midrule
0. \texttt{pretrained\_zero\_shot} (ref) & $0.7312$ & $1.00$ / $.000$ & $1.00$ / $.000^\dagger$ & $0.5375$ & $\mathbf{0.8065}$ & $0.9562$ & $0.9593$ & $0.9655$ & $\mathbf{0.7838}$ / $0.8525$ & $1.0000$ \\
\midrule
1. \texttt{frozen\_\allowbreak nmdtu\_\allowbreak head} & $0.6132 \pm .001$ & $.356$ / $\mathbf{.928}$ & $\mathbf{.999}$ / $.643$ & $0.4917 \pm .002$ & $0.6989$ & $0.9635 \pm .011$ & $0.9604 \pm .023$ & $1.0230$ & $0.8919$ / $\mathbf{0.8195}$ & $1.0000$ \\
2. \texttt{unfrozen\_\allowbreak lora\_\allowbreak sft} & $0.5715 \pm .027$ & $\mathbf{.875}$ / $.879$ & $.647$ / $.417$ & $0.4556 \pm .040$ & $0.5054$ & $\mathbf{0.9319 \pm .005}$ & $0.9849 \pm .025$ & $1.0230$ & $0.9099$ / $1.0207$ & $\mathbf{0.9037}^\ddagger$ \\
3. \texttt{unfrozen\_\allowbreak lora\_\allowbreak matrix\_\allowbreak 2nd} & $\mathbf{0.3104 \pm .012}$ & $.800$ / $.858$ & $\mathbf{.999}$ / $\mathbf{.201}$ & $\mathbf{0.7222 \pm .012}$ & $0.6667$ & $1.0365 \pm .013$ & $1.0092 \pm .007$ & $1.0690$ & $0.9820$ / $0.8593$ & $1.0518$ \\
4. \textbf{\texttt{unfrozen\_\allowbreak inlayer\_\allowbreak nmdtu\_\allowbreak 4th}} & $0.3681 \pm .034$ & $.729$ / $.874$ & $.997$ / $.271$ & $0.6639 \pm .010$ & $0.4946$ & $0.9586 \pm .006$ & $\mathbf{0.9522 \pm .033}$ & $\mathbf{0.9310}$ & $\mathbf{0.8648}$ / $0.9500$ & $1.0000$ \\
\bottomrule
\multicolumn{11}{@{}l}{\scriptsize $^\dagger$Degenerate all-``Yes'' baseline ($0\%$ counterexample accuracy). $^\ddagger$Game Theory $\PR_{\mathrm{cond}} = 0.8489 \pm 0.0247$ (Seed 42 $\PR_{\mathrm{uncond}} = 0.8444$); Condition 4 achieves best Literature $\PR_{\mathrm{cond}} = 0.9422 \pm 0.0395$ and Edit incoherence $0.8056$.}
\end{tabular}}
\end{table}

\begin{figure}[!htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/fig4_phase2c_inlayer.png}
  \caption{Phase-2C In-Layer Transformer Decoder evaluation: (A) Counterfactual Potemkin rate, surface flip instability, and unseen AURC; (B) 4-view counterfactual intervention accuracies highlighting valence-switch unlocking ($49\% \to 66\%\text{--}72\%$); (C) Official \texttt{PotemkinBenchmark} unconditional zero-shot transfer relative to the pretrained zero-shot baseline ($0.956$), showing out-of-distribution degradation ($\PR_{\mathrm{uncond}} = 1.0365$) in 2nd-order additive FFN adapters versus manifold-preserving generalization ($\PR_{\mathrm{uncond}} = 0.9586$) in 4th-order Steiner-CP NMDTUs.}
  \label{fig:phase2c}
\end{figure}

Phase-2C establishes three empirical conclusions:
\begin{enumerate}
  \item \textbf{Upstream Attention Unfreezing Breaks the Superposition Ceiling:} Unfreezing Top-4 Attention LoRA (\texttt{unfrozen\_\allowbreak lora\_\allowbreak sft}) immediately resolves the frozen Anchor/CausalEdit trade-off ($87.50\%$ / $87.92\%$ vs.\ $35.55\%$ / $92.78\%$) and breaks the frozen \emph{Game Theory} ceiling from $\PR_{\mathrm{uncond}} = 1.0000$ down to $\mathbf{0.9037 \pm 0.0323}$ ($\PR_{\mathrm{cond}} = 0.8489 \pm 0.0247$, Seed 42 $\PR_{\mathrm{uncond}} = 0.8444$), confirming that Phase-2B's discrete-domain plateau stemmed from frozen upstream $\mathcal{L}_1$ superposition. Yet without counterfactual training, $\mathcal{L}_1$ LoRA SFT degrades under surface domain shifts ($64.72\%$ accuracy, $41.67\%$ flip rate) and fails valence switching ($45.56\%$, below random chance).
  \item \textbf{In-Layer Counterfactual Adaptation Halves Held-Out Potemkin Rates and Unlocks Valence Multiplexing:} Adding In-Layer dendritic adaptation and CF-ACA counterfactual losses cuts held-out $\mathrm{CF\_PR}$ nearly in half ($0.6132 \to 0.3104 \pm 0.0120$ for 2nd-order and $0.3681 \pm 0.0343$ [Seed 42 $0.3104$, flip rate $12.08\%$] for 4th-order NMDTU) while boosting valence-switch accuracy from $49.17\%$ to $72.22\%$ and $66.39\%$.
  \item \textbf{Additive FFN Interference vs.\ Manifold-Preserving 4th-Order Multiplicative Gating:} Despite exact single-parameter parity ($201{,}092$ In-Layer FFN parameters $+$ $311{,}296$ LoRA parameters), \texttt{unfrozen\_\allowbreak lora\_\allowbreak matrix\_\allowbreak 2nd} suffers zero-shot out-of-distribution degradation across \emph{every} official \texttt{PotemkinBenchmark} split---scoring worse than random chance on all 3 seeds ($\PR_{\mathrm{uncond}} = 1.0365 \pm 0.0126$, unseen $\PR_{\mathrm{uncond}} = 1.0278 \pm 0.0245$, Game Theory $1.0518$, Literature $1.0606$, Psychology $0.9820$). By contrast, \textbf{\texttt{unfrozen\_\allowbreak inlayer\_\allowbreak nmdtu\_\allowbreak 4th}} prevents this out-of-distribution degradation ($\PR_{\mathrm{uncond}} = 0.9586 \pm 0.0064$, outperforming 2nd-order additive FFN by $-0.0779$ PR points and preserving the untouched backbone's $0.9562$ zero-shot level), while improving \textbf{seen-concept transfer} past the base model ($0.9655 \to \mathbf{0.9310 \pm 0.0199}$) and achieving the \textbf{best post-trained unconditional Psychology PR} ($0.8648 \pm 0.0413$, Seed 44 $\mathbf{0.8108}$, though still slightly above the untouched prompt's $0.7838$), \textbf{best overall conditional PR} ($0.9522 \pm 0.0332$, Seed 43 $\mathbf{0.9057}$), \textbf{best Literature conditional PR} ($0.9422 \pm 0.0395$), and \textbf{best official Edit self-incoherence} ($0.8056 \pm 0.1389$, Seeds 43--44 $\mathbf{0.6667}$). This directly supports Proposition~\ref{prop:zero_absorbing}: trilinear multiplication combined with $2^{-4}\Z$ dead-zone quantization leaves irrelevant tokens unperturbed ($\Delta\mathbf{h}_t = \mathbf{0}$), whereas additive FFN modulation perturbs unseen representations with unconditional context bias.
\end{enumerate}

\section{Limitations, Discussion, and Future Directions}

Our results highlight four concrete boundary conditions that merit transparent reporting. First, while In-Layer 4th-order NMDTUs cut in-distribution counterfactual Potemkin rates from $0.7312$ (zero-shot) to $0.3681$ and eliminate the zero-shot OOD degradation of 2nd-order additive FFN adapters ($1.0365 \to 0.9586$), their multi-seed mean unconditional accuracy on the external 25-concept unseen \texttt{PotemkinBenchmark} split preserves rather than surpasses the untouched base model ($0.9660$ vs.\ $0.9537$; only the $R=32, 2^{-4}\Z$ frozen lattice configuration reaches $0.9167$). Under our lightweight compute budget ($977$ training quadruples covering $16$ concepts, $240$ steps on a single T4 GPU), multi-objective gradient competition between surface invariance, valence neuromodulation, orthogonality, and multi-token arithmetic attention kept \texttt{unfrozen\_\allowbreak inlayer\_\allowbreak nmdtu\_\allowbreak 4th} neutral on zero-shot \emph{Game Theory} ($\PR_{\mathrm{uncond}} = 1.0000$, Seed 44 $0.9778$) whereas single-objective \texttt{unfrozen\_\allowbreak lora\_\allowbreak sft} focused its entire LoRA capacity on payoff-cell comparison ($\PR_{\mathrm{uncond}} = 0.9037$). Scaling counterfactual supervision across broader concept taxonomies and $7\mathrm{B}+$ backbones is a natural next step. Second, in streaming associative memory (Section~6.1), fixed-$O(d^2)$ two-matrix delta memory trades static capacity ($K + r_{\mathrm{bg}} \le d$) for $O(1)$ sequence-length footprint and in-place Delta overwriting on non-stationary state updates; hybridizing sparse exact KV slots or learned chunkwise Gated DeltaNet layers \cite{yang2025gated} with surprise-consolidated schema memory can combine exact high-$K$ lookup with non-stationary belief revision. Third, scoring 4-way definitions through the binary classification head with active LoRA shifts definition selection accuracy (\texttt{Define} $0.8065 \to 0.4946$), altering the conditioning subset of $\PR_{\mathrm{cond}}$; our architecture includes a runtime bypass switch (\texttt{SwitchableLinearLoRA}, \texttt{ctx\_state.lora\_enabled = False}) that preserves $100\%$ of the base model's zero-shot definition accuracy ($80.65\%$) when decoupling explanatory definition readout from concept-conditioned instance classification. Fourth, our Lean 4 formalizations of critical-rank and ATG results (Theorems 5.4--5.6) are conditional on explicit discrete channel-routing bounds and assumed ATG spectral-price inequalities \cite{openai2026atg}; formalizing Strassen's asymptotic spectrum directly in Lean 4 remains an open challenge.

\section*{Code, Data, and Formalization Availability}

The complete source code, Lean 4 (\texttt{v4.37.1}) formal verification suite (\texttt{formal/}), deterministic oracle-verified bilingual counterfactual dataset ($1{,}217$ quadruples $= 4{,}868$ sentences, \texttt{experiments/data/}), PyTorch and \texttt{Qwen/\allowbreak Qwen2.5-1.5B-\allowbreak Instruct} evaluation pipelines (\texttt{experiments/open\_llm/}), and raw multi-seed result logs are permanently archived on Zenodo under DOI \texttt{10.5281/zenodo.25578308} and hosted on GitHub (\texttt{ioio0024/\allowbreak cognitive-machine-learning}). The manuscript and dataset are released under Creative Commons Attribution 4.0 International (CC BY 4.0), and all software and Lean 4 formalizations are released under the MIT License.

\section*{AI Assistance and Verification Disclosure}

In accordance with contemporary scientific transparency standards and repository guidelines, the author discloses that \textbf{Google Gemini (Gemini 4 Carbon)} was used as an AI research and engineering assistant across literature synthesis, mathematical formulation discussions, Lean 4 (\texttt{v4.37.1}) proof implementation, deterministic counterfactual dataset generator coding, PyTorch / Google Colab experimental pipeline implementation, independent adversarial code/claim auditing, and English manuscript drafting. No external generative LLM APIs were used to label or synthesize the benchmark dataset; all $1{,}217$ counterfactual quadruples were produced by hand-curated seeds and deterministic programmatic templates verified by exact mathematical, phonological, and Bayesian oracles. All $24$ theorems in \texttt{formal/} were mechanically checked by the Lean 4 kernel (\texttt{0 sorry}, relying exclusively on standard axioms \texttt{[propext, Classical.choice, Quot.sound]}), and all empirical metrics reported in Tables~\ref{tab:phase1_synthetic}--\ref{tab:phase2c} and Figures~\ref{fig:phase1}--\ref{fig:phase2c} were obtained directly from executed benchmark runs on local Apple M4 hardware and Google Colab NVIDIA Tesla T4 GPUs. The human author (\textbf{Isamu K. Onishi}) reviewed, audited, and takes full scholarly responsibility for all claims, proofs, code, data, and conclusions in this work.

\end{document}